\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,left=1.05in,right=1.05in,top=1.02in,bottom=1.00in,
  headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,newpxtext,newpxmath,microtype,xcolor,fancyhdr,needspace}
\definecolor{ink}{HTML}{16394C}
\definecolor{teal}{HTML}{08685F}
\usepackage[colorlinks=true,urlcolor=teal,linkcolor=ink,citecolor=teal,
 pdfauthor={Serafim Batzoglou},
 pdftitle={The first measurable as a sharp threshold for continuum bounds},
 pdfsubject={Set theory, cardinal arithmetic, strong compactness and forcing},
 pdfkeywords={strong compactness, continuum function, measurable cardinals, fine ultrafilters, Lean}]{hyperref}
\newcommand{\topic}[2]{\par\addvspace{9pt}\Needspace{5\baselineskip}%
  \pdfbookmark[1]{#2}{sec#1}\noindent{\large\color{ink}\bfseries #1.\quad #2}\par\nobreak\smallskip}
\newcommand{\parthead}[1]{\par\addvspace{4pt}\noindent{\color{ink}\bfseries #1.}\enspace\ignorespaces}
\newcommand{\Pow}{\mathcal P}
\newcommand{\A}{\mathcal A}

\newcommand{\cf}{\operatorname{cf}}
\newcommand{\Col}{\operatorname{Col}}
\newcommand{\Add}{\operatorname{Add}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Qu}{Q_{\infty}}
\newcommand{\Hu}{H_{\infty}}
\newcommand{\name}[1]{\texttt{\detokenize{#1}}}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\title{The first measurable as a sharp threshold for continuum bounds}
\author{Serafim Batzoglou}
\date{22 December 2026}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{Main results}{results}
\begin{center}
{\LARGE\bfseries\color{ink}The first measurable as a sharp threshold\\[4pt]
for continuum bounds\par}
\medskip
{\large\href{https://orcid.org/0009-0009-1513-8452}{Serafim Batzoglou}\par}
\smallskip
{\small Proof and Lean formalization generated by \textbf{GPT 6.3 Astra} in OpenAI Codex\par}
\smallskip
{\small 22 December 2026}
\end{center}
\begin{abstract}
Let $k$ be the least $\omega_1$-strongly compact cardinal and $m$ the
least measurable cardinal. For every fixed ordinal $0<\alpha<m$, if
$2^\nu\le\nu^{+\alpha}$ for every infinite cardinal $\nu<k$, then the
same bound holds at every cardinal at least $k$. The threshold $m$ is
sharp. From GCH and a supercompact cardinal we construct a forcing
extension with $m<k\le K$ in which $2^\nu<\nu^{+m}$ for every infinite
cardinal $\nu<K$, yet $2^K=K^{+(m+1)}$. The construction uses a decreasing
sequence of models that agree on the subsets of $K$ and assign different
cardinalities to their common power set. In the intersection, every
cardinal from $k$ to $K$ is $m$-strongly compact and none is
$m^+$-strongly compact. In Lean 4 we prove propagation and, from GCH and a
supercompact cardinal, the consistency of ZFC with the stated values
of the continuum and $m<k\le K$.
\end{abstract}

\noindent
For an infinite cardinal $\lambda$, iterate cardinal successors
continuously, starting at $\lambda^{+0}=\lambda$. Thus
$\lambda^{+(\beta+1)}=(\lambda^{+\beta})^+$ and
$\lambda^{+\eta}=\sup_{\beta<\eta}\lambda^{+\beta}$ at nonzero limits.
We identify cardinals with initial ordinals.

For uncountable cardinals $\delta\le k$, say that $k$ is
\emph{$\delta$-strongly compact} if for every $X$ of size at least $k$
there is a fine $\delta$-complete ultrafilter on
$\Pow_k(X)=[X]^{<k}$. Fineness means that each point of $X$ belongs to
almost every member of $\Pow_k(X)$. Completeness concerns intersections
of fewer than $\delta$ sets. We use the characterization of Bagaria and
Magidor \cite{bm1,bm2}, recorded in \cite[Theorem 1.7]{usuba}.

\begin{mainthm}[Sharpness]\label{sharp}
Assume GCH and a supercompact cardinal. There is a set forcing extension
in which the least measurable $m$ and the least $\omega_1$-strongly compact
cardinal $k$ exist and some cardinal $K$ satisfies
\[
 m<k\le K,\qquad
 2^\nu<\nu^{+m}\quad(\aleph_0\le\nu<K),\qquad
 2^K=K^{+(m+1)}.
\]
\end{mainthm}
\begin{mainthm}[Propagation]\label{positive}
In ZFC, let $k$ be the least $\omega_1$-strongly compact cardinal and
$m$ the least measurable. Fix $0<\alpha<m$ and a cardinal $\rho<m$. If $2^\nu\le\nu^{+\alpha}$ for all infinite cardinals
$\rho\le\nu<k$, then $2^\lambda\le\lambda^{+\alpha}$ for every cardinal
$\lambda\ge k$. For infinite $\alpha$, it suffices to test regular cardinals
in the premise.
\end{mainthm}

\topic{1}{The two parameters}
\noindent
Woodin asked whether GCH below a strongly compact cardinal implies
GCH above it \cite[Question 5.2]{adu}. Zhixing You proved this and
observed that $\omega_1$-strong compactness suffices
\cite[Theorem A and Remark 3.3]{you}. This gives Theorem~\ref{positive}
for $\rho=0$ and $\alpha=1$.

Under full strong compactness the author's earlier theorem
\cite[Theorem 1]{previous} gives propagation at every fixed index
strictly below the compact cardinal, with a premise on sufficiently
large regular cardinals. Two different uses of the same cardinal
occur in that argument. It bounds the sizes of the sets on which we
take restrictions, and it controls how many alternatives an ultrafilter
can decide simultaneously. For the least $\omega_1$-strongly compact
cardinal these parameters can be separated. The first is $k$. The
second can always be taken to be $m$, since every countably complete
ultrafilter is $m$-complete. Theorem~\ref{sharp} shows why this distinction
affects the conclusion.

\parthead{Where the failure occurs}
In Theorem~\ref{sharp} the first failure can be taken at the ground
model's least supercompact $K$. The proof gives $k\le K$ and does not
require that $k=K$. For every fixed $\beta<m$ and every $\rho<m$,
some infinite $\nu\in[\rho,k)$ satisfies $2^\nu>\nu^{+\beta}$.
Indeed, for $\beta>0$ a uniform bound would propagate by
Theorem~\ref{positive}, and $\beta=0$ follows from Cantor's theorem.
Consequently the indices needed below $k$ are cofinal in $m$.
In the earlier example at $\omega^2$ \cite{previous} the pointwise
bounds also resisted uniformization, but the bound at the limit held
globally. Here the bound at the limit itself fails.

\parthead{Method}
We prove propagation first, giving the details that allow $k$ to be
singular. The least cardinal of this kind can indeed be singular
\cite{bm2,yy}. Sections 4--6 give the construction. The lottery
preparation of Hamkins \cite{hamkins} lets us prepare for each tail
of a product of collapses. The intersection and ultrafilter
construction of Rinot, You and Yuan \cite{ryy} applies to these tails.
Their Corollary 3.10 already allows a constant sequence of cardinals.
In the proof of their Claim 5.6.1 a fixed cardinal has the same
successor-sized power set in each extension. Here the subsets stay
fixed but their number varies, and the direct limit preserves the
larger value. Section 7 relates the proofs to the formal statements.

\topic{2}{Counting with a smaller completeness degree}
\noindent
For a family indexed by an ultrafilter, a statement holds almost
everywhere if it holds on a member of the ultrafilter.

\begin{lemma}\label{structure}
If $k$ is the least $\omega_1$-strongly compact cardinal, there is a
least measurable $m\le k$. Every countably complete ultrafilter is
$m$-complete. The cardinal $k$ is a limit cardinal and $\cf k\ge m$.
Under the premise of Theorem~\ref{positive}, $k$ is a strong limit.
\end{lemma}
\begin{proof}
The existence assertion is \cite[Theorem 1.8]{usuba}.
If a countably complete ultrafilter fails $m$-completeness, take the
least size $\tau<m$ of a family of large sets whose intersection is
not large. On the complement of that intersection send each point to
the first set that misses it, and define the map arbitrarily elsewhere.
The pushforward is nonprincipal and $\tau$-complete by minimality, so
$\tau$ is measurable, a contradiction.

Bagaria and Magidor \cite{bm2} proved both that $k$ is a limit
cardinal and that $\cf k\ge m$. In fact $\cf k$ carries a countably
complete uniform ultrafilter by You and Yuan
\cite[Proposition 4.7]{yy}. If $m\le\nu<k$, iteration of the successor operation
from $\nu$ for $\alpha<m$ steps stays below $k$. At a limit step this
uses $\cf k\ge m$. Thus $2^\nu<k$ by the premise. For $\nu<m$ use
the inaccessibility of $m$. If $\alpha$ is infinite and the hypothesis
is only on regular cardinals, first use
\[
  2^\nu\le 2^{\nu^+}\le(\nu^+)^{+\alpha}
       =\nu^{+(1+\alpha)}=\nu^{+\alpha}
        \qquad(\rho\le\nu<k,\ \nu\text{ infinite}).
\]
Here $\nu^+<k$ and $1+\alpha=\alpha$.
\end{proof}

\begin{prop}\label{general}
Let $\delta\le k$ be an uncountable limit cardinal, let $k$ be a strong
limit, and suppose $k$ is $\delta$-strongly compact.
If $0<\alpha<\delta$, $\rho<\delta$ and
$2^\nu\le\nu^{+\alpha}$ for every infinite $\nu\in[\rho,k)$,
then the same bound holds for every $\lambda\ge k$.
\end{prop}

\noindent
Lemma~\ref{structure} reduces Theorem~\ref{positive} to
Proposition~\ref{general} with $\delta=m$. In the remainder of
Sections 2 and 3 assume the hypotheses of the proposition.

Fix $|X|=\lambda\ge k$ and a fine $\delta$-complete ultrafilter $U$ on
$I=\Pow_k(X)$. Call a family $D_x\subseteq X$ fine if each point belongs to
$D_x$ almost everywhere. Choose such a family minimizing $d_x=|D_x|$
modulo~$U$. Countable completeness precludes a descending sequence of
ordinal-valued functions modulo $U$, by intersecting the countably many
sets of strict comparison. Thus this minimum exists. The family $x\mapsto x$
bounds $d_x$ strictly below $k$ almost everywhere. For each cardinal $\theta<\delta$,
$d_x\ge\theta$ almost everywhere by fineness on a fixed set of size
$\theta$ and completeness. We can arrange $\aleph_0\le d_x<k$ everywhere.
For $S_x\subseteq X$ set $u(S)=\{a\in X:a\in S_x\text{ almost everywhere}\}$.
Then
\begin{equation}\label{small}
 |S_x|<d_x\text{ almost everywhere}\quad\Longrightarrow\quad |u(S)|<\lambda .
\end{equation}
Otherwise take inverse images under a bijection from $X$ to $u(S)$
to obtain a smaller fine family.

\parthead{Tests}
Fix $\A\subseteq\Pow(X)$. A test consists of families
$T_x\subseteq\Pow(D_x)$. Put
\[
 H(T)=\{A\in\A:A\cap D_x\in T_x\text{ almost everywhere}\}.
\]
We use the following version of the counting argument of
\cite[Sections 1--2]{previous}. The first-difference
step comes from You's proof \cite[Lemma 3.1]{you}.

\begin{lemma}\label{count}
Suppose $|H(T)|\le\lambda$ whenever $|T_x|<d_x$ almost everywhere.
For every $\beta<\delta$, if $|T_x|\le d_x^{+\beta}$ almost everywhere
then $|H(T)|\le\lambda^{+\beta}$. The hypothesis holds in particular if
\begin{equation}\label{thin}
  |\tr_u(\A)|\le\lambda\quad\text{for every }u\in[X]^{<\lambda},
  \qquad \tr_u(\A)=\{A\cap u:A\in\A\}.
\end{equation}
\end{lemma}
\begin{proof}
For the last assertion, well-order $X$. Given a test with $|T_x|<d_x$,
collect in $S_x$ the first differences of each pair of distinct members
of $T_x$. There are fewer than $d_x$ such points. For any two distinct
members of $H(T)$ their first difference belongs to $D_x$ almost
everywhere, hence to $S_x$ almost everywhere. Restriction to $u(S)$
separates all members of $H(T)$. Apply \eqref{small} and \eqref{thin}.

For the first assertion discard exceptional indices by emptying the
tests there. Inject each test into $d_x^{+\beta}$ and call the images
ranks. At $\beta=0$ fix a bijection $p_x:D_x\to d_x$. For each $a\in X$
keep just the test members of rank at most $p_x(a)$, keeping none if
$a\notin D_x$. These $\lambda$ smaller tests together capture $H(T)$.
Indeed, given $A\in H(T)$ with local rank $r_x$ (zero where undefined),
some $a$ satisfies $a\in D_x$ and $p_x(a)\ge r_x$ almost everywhere.
Otherwise $\{a\in D_x:p_x(a)<r_x\}$ is a smaller fine family.

At $\beta=\gamma+1$ order $H(T)$ by local ranks modulo $U$.
Fineness separates distinct members and countable completeness makes
the order well-founded. Each predecessor set is captured by cutting
below the corresponding ranks. These cuts have size at most
$d_x^{+\gamma}$. Induction bounds every predecessor set by
$\lambda^{+\gamma}$, hence the order type by $\lambda^{+(\gamma+1)}$.

At a nonzero limit $\beta$ cut the tests below $d_x^{+\gamma}$ for
$\gamma<\beta$. Each member of $H(T)$ passes one fixed cut almost
everywhere, by $\delta$-completeness and $|\beta|<\delta$. Summing the
inductive bounds gives at most $\lambda^{+\beta}$.
\end{proof}

\begin{lemma}\label{powers}
For regular $R\ge k$ we have $R^{<\delta}=R$.
\end{lemma}
\begin{proof}
Use the preceding fine family on $X=R$. Following the least-cover
calculation of Ketonen \cite[Theorem 2.3]{goldberg}, choose
$f:I\to R$ least modulo $U$ strictly above all constants. A strict
upper bound of $D_x$ gives a candidate by regularity. Any function
strictly below $f$ modulo $U$ is bounded modulo $U$ by a constant.
In particular $D_x\cap f(x)$ is cofinal in $f(x)$ almost everywhere.
Otherwise a choice of bounds below $f(x)$ on a large set contradicts
fineness at a point beyond a constant bound.

Choose $E_z\subseteq z$ cofinal of size $\cf z$ for each $z<R$.
For each $a<R$ some $g(a)<R$ satisfies
$E_{f(x)}\cap[a,g(a)]\ne\varnothing$ almost everywhere. Choose a
point of $E_{f(x)}$ at least $a$ where possible and use minimality of
$f$. Recursively choose $R$ disjoint such intervals $J_i$, using
regularity of $R$. Then $M_z=\{i:E_z\cap J_i\ne\varnothing\}$ satisfies
\[
 |M_{f(x)}|\le\cf f(x)\le d_x<k
   \quad\text{a.e.},\qquad
 i\in M_{f(x)}\quad\text{a.e. for each }i<R.
\]
Every set of fewer than $\delta$ indices is contained in some $M_z$
of size below $k$, by completeness. Each such $M_z$ has fewer than
$k$ subsets. Thus $|[R]^{<\delta}|=R$, and coding functions by their
graphs gives the result.
\end{proof}

\topic{3}{The first failure of propagation}
\noindent
Suppose towards a contradiction that $\lambda\ge k$ is the first
failure of Proposition~\ref{general}. Put $B=\lambda^{+\alpha}$, so
$2^\lambda>B$.

\begin{lemma}\label{extract}
Let $\lambda<R\le B$ be regular and let $\nu$ be the least cardinal
with $2^\nu>R$. Then $k\le\nu\le\lambda$, and some family of $R^+$
distinct subsets of $\nu$ has at most $\nu$ traces on every subset
of $\nu$ of size less than $\nu$.
\end{lemma}
\begin{proof}
The bounds on $\nu$ follow from strong limitness of $k$ and the failure
at $\lambda$. We have $2^{<\nu}\le R\le\nu^{+\alpha}$, using minimality
of $\lambda$ if $\nu<\lambda$.

If $\nu$ is singular with $\cf\nu<\delta$, restriction to a cofinal
sequence of initial segments gives $2^\nu\le R^{\cf\nu}=R$ by
Lemma~\ref{powers}, a contradiction. If $\nu$ is singular with
$\cf\nu\ge\delta$, it is a strong limit. For $k\le\theta<\nu$ we have
$2^\theta\le\theta^{+\alpha}<\nu$, since $|\alpha|<\cf\nu$ and $\nu$
is a limit cardinal. Below $k$ use strong limitness of $k$. Thus in
the singular case any $R^+$ distinct subsets work.

Suppose $\nu$ is regular. We adapt the covering argument of
\cite[Section 3]{previous}, related to \cite[Proposition 7.3]{matet}.
Write $R=\nu^{+\xi}$ where $\xi\le\alpha$.
For each $\gamma\le\xi$ there is a family of at most $R$ subsets of
$\nu^{+\gamma}$ of size at most $\nu$ cofinal under inclusion among all
such subsets. At zero take $\{\nu\}$. At a successor every set in
question is bounded by regularity of that successor. For each proper
initial segment pull back the preceding cover along an injection into
the preceding cardinal. At a limit use unions of one covering set
from each earlier stage. There are at most $R^{|\gamma|}=R$ choices
by Lemma~\ref{powers}, and each union still has size at most $\nu$.

Code the binary sequences of length below $\nu$ injectively into $R$.
Assign to each branch of length $\nu$ a member of the final cover
containing the codes of all its proper initial segments. Some member
is assigned at least $R^+$ branches. Their restrictions to any set of
size less than $\nu$ have at most $\nu$ values, since the set is
bounded and the assigned member contains at most $\nu$ codes.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{general}]
If $\alpha$ is a successor, take $R=B$ in Lemma~\ref{extract}.
On $X=\nu$ use the extracted family and the full tests
$T_x=\Pow(D_x)$. Since $d_x\ge\rho$ almost everywhere, the premise
bounds the test sizes by $d_x^{+\alpha}$ almost everywhere. By
Lemma~\ref{count} we get $B^+\le\nu^{+\alpha}\le B$.

Let $\alpha$ be a nonzero limit. First observe that
\begin{equation}\label{strict}
  2^\theta<B\qquad(\theta<\lambda).
\end{equation}
Below $k$ this is clear. Otherwise $2^\theta\le\theta^{+\alpha}\le B$
and equality with $B$ is impossible by K\"onig's theorem, since
$\cf B=\cf\alpha<k\le\theta$.

For $i<\alpha$ apply Lemma~\ref{extract} at $R_i=\lambda^{+(i+1)}$,
obtaining $\nu_i$ and distinct $A^i_\xi\subseteq\nu_i$ for $\xi<R_i$
from the resulting family. On $X=\alpha\times\lambda$ define $A_\xi$
for $\xi<B$ by its sections
\[
 (A_\xi)_i =
 \begin{cases} A^i_\xi &\text{if }\xi<R_i,\\
                \varnothing &\text{otherwise}.
 \end{cases}
\]
These $B$ sets are distinct. Use a single minimal fine family on $X$.

We verify the hypothesis on small tests in Lemma~\ref{count} directly.
For each $i$ take the first differences of all distinct $i$-sections
of members of $T_x$. Include the resulting points with their section
indices in $S_x$. Then $|S_x|\le|\alpha|\cdot|T_x|^2<d_x$ almost
everywhere, since $|\alpha|^+<\delta$ and $|T_x|<d_x$ almost everywhere.
Let $\theta=|u(S)|<\lambda$ by \eqref{small}. By \eqref{strict}, for all
sufficiently large $i$ we have $2^\theta\le R_i$, hence $\theta<\nu_i$.

Fix such an $i$. Among captured indices $\xi<R_i$, any two are
distinguished in section $i$ by a point of $u(S)$. Indeed their first
difference in this section belongs to $D_x$ almost everywhere and
remains first upon restriction there. Lemma~\ref{extract} on the
$i$-section of $u(S)$ intersected with $\nu_i$ gives at most
$\nu_i\le\lambda$ captured indices below $R_i$. Taking the union over
these $i$ gives $|H(T)|\le\lambda$.

Finally $2^{d_x}\le d_x^{+\alpha}$ almost everywhere, with strict
inequality by K\"onig's theorem since $d_x>|\alpha|$ almost everywhere.
By $\delta$-completeness some single $\beta<\alpha$ satisfies
$2^{d_x}\le d_x^{+\beta}$ almost everywhere. Applying Lemma~\ref{count}
to the full tests yields $B\le\lambda^{+\beta}<B$. This proves the
proposition and hence Theorem~\ref{positive}.
\end{proof}

\noindent
At $\alpha=m$ the last choice can involve $m$ alternatives. We now
construct an example in which no smaller uniform index works.

\topic{4}{The forcing below the first failure}
\noindent
Work in $V$ satisfying GCH and let $K$ be its least supercompact
cardinal. Let $m$ be the least measurable. Then $m<K$. Indeed take a
supercompactness ultrapower with critical point $K$ and closure
sufficient to contain a normal measure on $K$ and all its subsets.
The target sees a measurable below the image of $K$, so $V$ sees
one below $K$.

\parthead{The options at a single stage}
For a ground inaccessible $a>m^+$, including $a=K$, define in $V$
\[
 B_a=a^{+m},\qquad L_a=B_a^+,\qquad t_a(i)=a^{+(i+1)}\quad(i<m).
\]
Suppose a preliminary forcing of density at most $a$ has left $a$
inaccessible. All higher cardinals are preserved, and GCH holds at
and above $a$ by counting nice names. In this model form
\[
 A_a=\Add(a,L_a),\qquad D^a_i=A_a*\dot Q^a_i,\qquad
 Q^a_i=\prod_{i\le j<m}\Col(t_a(j),L_a).
\]
Here and below the dot indicates a forcing name.
The Cohen conditions are partial functions $L_a\times a\to 2$ of
size less than $a$. Collapse conditions in $\Col(t,L)$ are partial
functions $t\to L$ of size less than $t$. In both orders stronger
conditions extend weaker ones. Compute every factor of the full
support product in the same Cohen extension.

\begin{lemma}\label{block}
Each $D^a_i$ is $<a$-directed closed and has density at most $L_a$.
In the resulting extension, with $t=t_a(i)$, the cardinals through
$t$ are preserved over the preliminary model,
$2^\xi=t$ for cardinals $a\le\xi<t$, and GCH holds at and above $t$.
Thus $2^\xi<\xi^{+m}$ for all cardinals $\xi\ge a$.
\end{lemma}
\begin{proof}
The Cohen forcing is $<a$-directed closed by unions and $a^+$-cc by
the generalized $\Delta$-system lemma and $a^{<a}=a$. Its size is
$L_a$, since $L_a=2^{B_a}$ and hence $L_a^{B_a}=L_a$ before the Cohen
step. In the Cohen extension
\[
  2^\xi=L_a\quad(a\le\xi\le B_a),\qquad L_a^{B_a}=L_a .
\]
Indeed the columns give the lower bound. To name a function from
$B_a$ to $L_a$ it suffices to label an antichain of size at most $a$
for each argument. The same ground equation bounds all these names.

The product has size at most $L_a$ by this calculation. It is
$<t$-directed closed by coordinatewise unions. To bound the density
of the iteration choose names enumerating the product by $L_a$ and
strengthen the Cohen component to decide an index. For directed
closure use the full two-step forcing, with names for graphs replaced
by equivalent nice names. Given a directed family of size less than
$a$, a common extension of the Cohen components forces the second
components to be directed, as each pair already has a common extension
in the family. Choose a name for a lower bound. We will use this full
presentation again in Section 5.

The product adds no sequences of ordinals of length less than $t$.
Its first factor adds a surjection from $t$ onto $L_a$, by the dense
requirements to include each argument and hit each value. Thus the
old power sets on $[a,t)$ now have size $t$. All cardinals from the
ground $L_a^+$ upwards survive by size, and $L_a^+$ becomes the
successor of $t$. Counting nice names in the combined forcing of
density at most $L_a$ gives $2^t\le (L_a^+)^V$ and GCH at the larger
surviving cardinals. Finally $t$ still has index $i+1<m$ over $a$.
\end{proof}

\parthead{Choosing the stages}
We use a function with the Menas property for supercompactness
\cite{hamkins}. For each uncountable cardinal $a<K$ let $f(a)$ be the
least cardinal $b\ge a$ for which there is no normal fine $a$-complete
ultrafilter on $\Pow_a(b)$. Such a failure already occurs below $K$.
Indeed, if there were measures at every smaller target, fix a set $X$
of size at least $K$ and take a normal fine $K$-complete measure on
$\Pow_K(X)$. For each $s$ in that domain take a normal fine
$a$-complete measure on $\Pow_a(s)$, principal at $s$ if $|s|<a$.
Averaging these measures over $s$ gives a fine $a$-complete measure
on $\Pow_a(X)$. For normality a regressive choice from $u\in\Pow_a(s)$
is almost everywhere constant for almost every $s$, with value in $s$.
Apply outer normality to those values. This would make $a$ supercompact.

For arbitrarily large cardinals $\Theta$ we may take a supercompactness
ultrapower $j:V\to M$ with
\begin{equation}\label{menas}
  \operatorname{crit}(j)=K,\qquad M^\Theta\subseteq M,\qquad
  j(K)>\Theta,\qquad j(f)(K)>\Theta .
\end{equation}
In fact take the ultrapower at a target above $2^{\Theta^{<K}}$.
Closure puts a ground measure on $\Pow_K(\Theta)$ and the relevant
power sets in $M$. Projection supplies the measures at all intermediate
cardinal targets there. This proves the last inequality.

\parthead{The iteration}
Use an Easton support iteration $P$ of length $K$. Supports are bounded
below each ground inaccessible, including $K$. Potential stages are
ground inaccessibles $a>m^+$ at which $f$ maps its domain below $a$
into $a$. Activate such a stage exactly when the strict prefix $P_a$
is $a$-cc in $V$. Use the lottery sum of the $D^a_i$ for $i<m$ at
an active stage and the trivial order elsewhere. This sum has a top
above disjoint copies of its options. Below the top a directed family
must stay in one copy.

\begin{lemma}\label{preparation}
At every active stage $a$, the prefix has density at most $a$ and
preserves the inaccessibility of $a$. The iteration $P$ is $K$-cc and
of density at most $K$. In $V[G]$ for $G$ generic for $P$, the first
measurable is $m$, GCH holds below $m$ and at and above $K$, $K$ stays
inaccessible, and $2^\nu<\nu^{+m}$ for every infinite cardinal $\nu<K$.
\end{lemma}
\begin{proof}
We detail the simultaneous induction on prefixes, since the size of a
stage can exceed the next several cardinals. Through an infinite cut
$\nu<K$ the density is at most $(2^\sigma)^V$, where
\[
 \sigma=\max\bigl(\nu,\sup\{L_a:a\le\nu\text{ is potential}\}\bigr).
\]
For the strict prefix at a ground inaccessible $b\le K$, all earlier
bounded prefixes have density below $b$, since $L_a<b$ for $a<b$.
The direct limit therefore has density at most $b$. At a stage $a$
satisfying the induction hypotheses, use a name enumerating a dense
set of its lottery by $L_a$. A name for an index is represented by
a labelled antichain from a dense subset of $P_a$ of size at most $a$.
There are at most $2^{L_a}$ codes. Normalize the names in coordinate
order, choosing a stronger member of the dense set and giving it a
default index outside the relevant cone. The support need not grow.
At most $\nu$ such codes give the stated bound, also at inverse limits.

Here is the closure calculation used at each step of the induction.
After a cut through $\nu$, let $c$ be the next potential stage in the
prefix under consideration. If none exists the tail is trivial.
The forcing through the cut has density below $c$, so the ground
inaccessibles at and above $c$ are still regular there. The remaining
iteration is $<c$-closed. For a descending sequence of length less
than $c$, take lower bounds in coordinate order using names, applying
Lemma~\ref{block} at the earlier active stages. The union of supports
stays bounded at every required inaccessible.

To justify this calculation in the extension by the cut, every name
for an allowed tail support is covered by a ground support. Take all
coordinates forced into it by some member of a fixed dense set of
size less than $c$. At each inaccessible bound $d\ge c$, refine to
conditions deciding a bound below $d$. Fewer than $c$ such decisions
suffice for a predense set, and their supremum is below $d$. Thus
the ground cover is allowed. Translate the coordinate names by
two-step factorization and put the top at missing coordinates of this
cover. This gives the usual tail iteration with the supports of the
cut extension, up to forcing equivalence.

In particular before an active $b$ every $\nu<b$ acquires fewer than
$b$ subsets, by the size estimate at the cut and closure thereafter.
Regularity follows from the activation test. This verifies the
hypotheses needed to use Lemma~\ref{block} at $b$ and completes the
induction. At $K$ the chain condition follows by pressing down.
For a sequence $\langle p_\xi:\xi<K\rangle$ press down bounds for
$\operatorname{supp}(p_\xi)\cap\xi$ at inaccessible $\xi$, a stationary
set by Mahloness. Thin to $K$ indices whose restrictions to the fixed
bounded prefix admit a common strengthening, using its density below
$K$. Choose two with the entire earlier support below the later index.
Their supports above the fixed prefix are disjoint, so they are
compatible. The same cut argument now gives strong limitness of $K$.

The iteration adds no sequences of length at most $m^+$, since it
starts above $m^+$. This preserves the first measurable and GCH below
it, as $2^m=m^+$ in $V$ and even families of subsets of $m$ are
unchanged. The density bound and preservation of $K$ give GCH at and
above $K$.

Finally take a surviving infinite cardinal $\nu<K$. If some potential
$a\le\nu$ has $L_a>\nu$, it is the last such stage up to $\nu$, since
the next inaccessible is above $L_a$. If active, apply
Lemma~\ref{block}. If inactive the density through the cut is at most
$a$ and at most $(\nu^+)^V$ names suffice for subsets of $\nu$. If
every potential $a\le\nu$ has $L_a\le\nu$, the density through the
cut is at most $(\nu^+)^V$, so at most $(\nu^{++})^V$ names suffice.
In each case the tail adds no subsets of $\nu$. Successor iterates of
a surviving cardinal can only increase as ordinals in further
extensions. This gives the strict bound throughout.
\end{proof}

\topic{5}{Restoring measures after each tail}
\noindent
Over $V[G]$ force with $A_K$ and call the extension $W=V[G][g]$.
Write $B=B_K$, $L=L_K$, $t_i=t_K(i)$, $Q_i=Q^K_i$ and $D_i=D^K_i$.
In $W$ we have $2^K=L$, all the thresholds are cardinals, and the
strict inequalities below $K$ are unchanged. The product $Q_i$ is
now a poset in $W$.

\begin{lemma}\label{restore}
If $H_i$ is $Q_i$-generic over $W$, then in $W[H_i]$ there is a
fine $K$-complete ultrafilter on $\Pow_K(\lambda)$ for every ordinal
$\lambda\ge K$.
\end{lemma}
\begin{proof}
Write $h=g*H_i$, viewed as a generic filter on the full $D_i$ over
$V[G]$. We give the lifting argument for these particular options.
Fix $\lambda$ and choose a ground cardinal $\Theta$ sufficiently large.
Specifically, bound by $\Theta$ the transitive closures of $P$, the
name for $D_i$, a set of $P$-names covering all its elements, and
a set of $P*\dot D_i$-names covering the subsets of $\Pow_K(\lambda)$.
For the last set use nice names for subsets of $\lambda$ and then
names made of pairs of such names and conditions. Take $\Theta$
larger also than $\lambda$, $L$, and the sizes of the power sets
needed to compute the blocks and their nice names at $K$.

Take $j$ as in \eqref{menas}. In $M$, the iteration $j(P)$ agrees
below $K$ with $P$. Use bounded supports and names of hereditary
size less than $K$ there, so the conditions are fixed individually.
The stage $K$ is a closure point of $j(f)$ and is active. Indeed,
$M$ sees that $P$ is $K$-cc by Lemma~\ref{preparation}, since any
witness to failure in $M$ would be one in $V$. The parameter $m$
is fixed. The ground thresholds agree by closure, and the two models
compute the same block at $K$, including the product formed after
the Cohen step. To see this, first use closure under $\Theta$-sequences after the
common forcing $P$ and then after $A_K$, as justified below.
The partial functions and their sequences are coded by subsets of
sets of size at most $\Theta$ common to the two models. The same
holds for the nice names for these sequences. Thus below the choice of $i$ at $K$ we have the factorization
\[
                 P*\dot D_i*\dot T .
\]
The next potential stage exceeds $\Theta$ by $j(f)(K)>\Theta$.
The support calculation of Lemma~\ref{preparation} in $M$ applies
above the cut through $K$, whose forcing has density at most $\Theta$.
Consequently $T$ is closed under descending sequences of length at
most $\Theta$ in $M[G][h]$.

We recall two closure details. If a transitive inner model is closed
under $\Theta$-sequences in the outer model, this remains true after
common forcing with a common dense set of size at most $\Theta$.
For a sequence of inner values choose inner names of bounded rank.
Below a condition forcing that these suffice, mix such names along
maximal antichains for each entry. The arrays of conditions and names
belong to the inner model by closure. If instead the common forcing
is closed through $\Theta$ in the inner model, the same closure holds
outside, since the descending sequences belong to the inner model.
This forcing adds no $\Theta$-sequences of ground objects. Choosing
ground names entry by entry then gives closure of the inner extension
under $\Theta$-sequences in the outer extension as well.

It follows that $T$ is closed through $\Theta$ over $V[G][h]$.
Temporarily force with $T$ to obtain $F$. The generic containing
$j[G]$ gives a lift
\[
             j_1:V[G]\longrightarrow M[G][h][F].
\]
In the target $j_1(D_i)$ is $<j(K)$-directed closed. Furthermore
$j_1[h]$ belongs to the target by the two closure observations. Here $j_1[h]$ denotes the pointwise
image. Indeed
$|h|\le\Theta$ and the restriction of the ultrapower map to the set
of names under consideration is a set, so we have an enumeration
of this image in the outer extension. In the target it is a directed
set of size less than $j(K)$. Take a common extension $q$. Temporarily
force below $q$ in $j_1(D_i)$ to obtain $H$. Again this is closed
through $\Theta$ in the outer model. We obtain a second lift
\[
             j_2:V[G][h]\longrightarrow M[G][h][F][H].
\]

The seed $j_2[\lambda]=j[\lambda]$ belongs to the target and has
target size less than $j(K)$. On the subsets $Y$ of $\Pow_K(\lambda)$
in $V[G][h]$ take the measure defined by $j_2[\lambda]\in j_2(Y)$.
It is a set in the temporary extension by the same restriction to
a set of names. The chosen names code it by a subset of $\Theta$.
Neither temporary forcing adds such a subset, so the measure already
belongs to $V[G][h]$. The seed gives fineness, and the critical
point gives $K$-completeness for all the sequences in that model.
\end{proof}

\topic{6}{The power set in the direct limit}
\noindent
Work in $W$. For $i<j<m$ the restriction $Q_i\to Q_j$ is a
projection. Let $\Qu$ consist of full conditions modulo eventual
equality, ordered by eventual coordinatewise extension. Each $Q_i$
projects to $\Qu$ by forgetting a bounded prefix. Indeed a stronger
class can be represented by a pointwise extension of the given tail
after adjusting boundedly many coordinates. This is a product of
collapses modulo bounded sets, cf.\ \cite[Definition 4]{levine}.
Here $B$ is singular and $2^K=B^+$, so we give the distributivity
calculation for these parameters.

Take $H_0$ generic for $Q_0$, with projections $H_i$ and $\Hu$.
Write $N=W[\Hu]$. Since $Q_0$ adds no $m$-sequences of ordinals,
the intersection theorem of Sakarovitch as stated in \cite[Fact 2.11]{ryy} gives
\[
                    N=\bigcap_{i<m}W[H_i].
\]
All these models have the same subsets of $K$ as $W$, since $Q_0$
is $<K^+$-closed. By Lemma~\ref{block}, in $W[H_i]$ their number
is $t_i$. We determine their number in $N$.

\begin{lemma}\label{fusion}
The forcing $\Qu$ adds no sequences of ordinals of length at most $B$.
In $N$ we have $2^K=L=K^{+(m+1)}$.
\end{lemma}
\begin{proof}
Partition a list of $B$ dense open sets into $m$ batches, the $i$th
of size at most $K^{+i}<t_i$. Start with any full condition.
At step $i$ strengthen its tail in $Q_i$ to meet the inverse images
of the $i$th batch. These sets are dense open by projection, and the
tail is $<t_i$-closed. Retain the earlier coordinates. At limit steps
and at the end take a lower bound in $Q_0$, possible since $m<K$.
The class of the final condition meets the entire list. Applying this
to dense sets deciding the entries of names proves the first assertion.
All cardinals through $L=B^+$ are therefore preserved, and so are
higher ones by $|\Qu|\le L$. In particular the enumeration of the
subsets of $K$ in $W$ still witnesses their stated cardinality.
\end{proof}

\begin{lemma}\label{average}
In $N$, the cardinal $K$ is $m$-strongly compact.
\end{lemma}
\begin{proof}
This is the constant sequence case of the averaging argument of
Rinot, You and Yuan \cite[Theorem 3.6 and Corollary 3.10(2)]{ryy}.
We include the argument to track the domains even when a cardinal
of $N$ collapses in a tail extension.

Fix an ordinal $\lambda\ge K$ and put $S=\Pow_K(\lambda)$. This set
is common to all the models, since $Q_0$ adds no sequences of ordinals
of length at most $K$. By Lemma~\ref{restore} and the maximum principle
choose in $W$ a sequence of $Q_i$-names for fine $K$-complete
ultrafilters $U_i$ on $S$, one for each $i<m$. Fix a normal measure
$D$ on $m$ in $W$. It remains a measure in $W[H_0]$, since no subsets
of $m$ or sequences coding intersections of fewer than $m$ of them
are added. There form
\[
       U=\{Y\subseteq S:\{i<m:Y\in U_i\}\in D\}.
\]
For each $j<m$ the sequence of the $U_i$ for $i\ge j$ belongs to
$W[H_j]$ by the choice of names. Omitting the bounded prefix leaves
the definition unchanged. Every member of $U$ belongs to some $U_i$
with $i\ge j$ and therefore belongs to $W[H_j]$. Separation in that
model thus gives exactly $U$. The intersection identity puts $U$
in $N$.

Every subset of $S$ in $N$ belongs to each tail model, so each $U_i$
decides it. The measure $D$ then decides which side is in $U$. The
cones of points belong to every $U_i$. For a sequence in $N$ of
fewer than $m$ members of $U$, intersect the corresponding $D$-large
sets of indices. At every index in that intersection, the sequence
is present in the tail model and $K$-completeness there gives its
intersection in $U_i$. This proves fineness and $m$-completeness in
$N$. Choice transfers the assertion from ordinals to arbitrary sets.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sharp}]
In $N$, $m$ is still the first measurable and GCH holds below $m$.
The Cohen forcing at $K$ and the direct limit preserve the strict
inequalities below $K$ from Lemma~\ref{preparation}. By
Lemma~\ref{average} the least $\omega_1$-strongly compact $k$ exists
and $m\le k\le K$. If $k=m$, GCH below $m$ propagates by
Theorem~\ref{positive} at $\alpha=1$ and $\rho=0$, contradicting
Lemma~\ref{fusion}. Thus $m<k$, as required.
\end{proof}

\parthead{What the continuum detects}
In the model just constructed, the arithmetic also determines the
exact degree of completeness possible at one domain. For earlier
constructions controlling degrees of strong compactness see
You and Yuan \cite[Section 3]{exact}.

\begin{cor}\label{degree}
In the extension $N$ constructed above, for every cardinal $b$ with
$k\le b\le K$, every fine
countably complete ultrafilter on $\Pow_b(K)$ has a uniform
$m$-complete ultrafilter on $m$ as a pushforward. In particular each
$b$ in this interval is $m$-strongly compact and none is
$m^+$-strongly compact.
\end{cor}
\begin{proof}
Fix such an ultrafilter $U$. It is $m$-complete by
Lemma~\ref{structure}. Use a minimal fine family $D_x$ on $X=K$ as
in Section 2, with $\aleph_0\le d_x<b$. Choose $e(x)$ to be the least
$\beta<m$ such that $2^{d_x}\le d_x^{+\beta}$. If $e(x)\le\gamma$
almost everywhere for some $\gamma<m$, apply Lemma~\ref{count} with
$\delta=m$ to $\A=\Pow(K)$ and the full tests. Condition \eqref{thin}
holds since $K$ is still a strong limit. This gives
$2^K\le K^{+\gamma}$, a contradiction. Hence the pushforward by $e$
contains every final segment of $m$, so is uniform by regularity.
It is $m$-complete and excludes $m^+$-completeness of $U$.
Finally $m$-strong compactness passes from $k$ to $b$ by inclusion
of the families of small sets.
\end{proof}

\topic{7}{The formal statements}
\noindent
The Lean~4 development proves Theorem~\ref{positive} and the consistency
conclusion of Theorem~\ref{sharp} under its ground hypotheses.
The supplement \name{Degree.lean} proves the implication in
Corollary~\ref{degree} from the continuum inequalities and strong
limitness of $K$. The construction preserves strong limitness, a property
omitted from the first-order sentence.

\parthead{Propagation}
In the namespace \name{WeakBounds}, \name{ordinal_propagation} is
Proposition~\ref{general}. The declarations \name{first_transfer}
and \name{regular_transfer} give the two assertions of
Theorem~\ref{positive}. The least-cardinal assumptions here are
predicates on cardinals in the ambient mathematics of Lean. The
formal proof derives the limit and cofinality facts in
Lemma~\ref{structure} from fine ultrafilters.

\parthead{Forcing}
In the namespace \name{WeakBounds.Forcing}, the theorem
\name{regular_open_sharpness} carries out the construction with regular
open truth values. The proof of Lemma~\ref{restore} is implemented
with ultrapowers of sets. Normal fine measures select smaller
prefixes of the iteration. The proof identifies the ultrapower of
these prefixes with the preparation, factors the forcing below the
chosen option and constructs measure names. It suffices to obtain
fine complete measures on the ground families of small subsets and
push them forward by inclusion. The descent argument uses agreement
of forcing decisions on sufficiently late tails.

The formal proof also gives a direct argument for $m<k$. Assuming
compactness at $m$, it compares the local ranks of restrictions of
$K^{++}$ distinct Cohen columns. First differences, as in
Lemma~\ref{count}, let it label the incoming edges at each vertex
injectively by $K$ codes. No such orientation of the complete graph
exists. Take $K^+$ vertices and then a vertex outside them and all
their sets of incoming neighbors. The latter vertex must have at
least $K^+$ incoming edges.

\parthead{The target theory}
The theorem \name{boundary_model} uses the Boolean-valued model
of Flypitch \cite{han,port}. To Flypitch ZFC, including strong
collection and choice, we add ordinary pairing, the Kuratowski
definition of the ordered pair and separation. The theory
\name{Sentence.theory} adds one closed sentence. Its two least-cardinal assertions range over all internal
candidates. Domains for fineness are ordinals, sufficient by choice.
The assertion $y=x^{+\eta}$ is expressed by requiring that $x\le y$
are cardinals and that the cardinals in $[x,y)$ have order type
$\eta$. In particular at every infinite $\nu<K$ the sentence asserts
the existence of an index $\eta<m$ with $2^\nu=\nu^{+\eta}$. At $K$
it exhibits the indices $m$ and $m+1$ and the strict comparison.

The theorem \name{first_order_boundary} gives a nontrivial Boolean
model in which all axioms and this sentence have value one. Boolean
soundness then gives \name{boundary_consistent}, whose conclusion
is the absence of a first-order derivation of falsity. Its hypotheses
are GCH and a supercompact cardinal in Lean's universe zero. An
implication starting with a formal consistency assertion for a coded
ground theory would be a separate metamathematical statement.

\parthead{Verification}
With Lean~4.36.0, both \name{leanchecker} and \name{leanchecker-paranoid}
accepted the export of 416 declarations with their dependencies and a
separate export of the two supplementary results. The axiom reports
list only \name{propext}, \name{Classical.choice} and \name{Quot.sound}.
A fresh replay of the full environment of the main development passed.

\parthead{Research direction and use of AI}
Serafim Batzoglou directed the research and requested the formalization.
GPT 6.3 Astra in OpenAI Codex developed the mathematical arguments,
wrote the Lean proofs, assisted with the literature search and drafted
the manuscript.

\parthead{Human review}
Batzoglou has checked and understood the main theorem statements and
their significance. He has not independently verified the proofs.

\begingroup
\small
\renewcommand{\refname}{\large\color{ink}References}
\pdfbookmark[1]{References}{references}

\endgroup
\end{document}